\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Disproof of the Inhomogeneous Mixed Littlewood Conjecture of Bugeaud, Drmota, and de Mathan},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\q}[2]{[#1]_{#2}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\Zp}{\mathbb Z_p}

\title[Disproof of the Inhomogeneous Mixed Littlewood Conjecture]{Disproof of the Inhomogeneous Mixed Littlewood Conjecture of Bugeaud, Drmota, and de Mathan}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For every prime $p$, we construct an explicit badly approximable real number $\alpha_p=\sum_{j\ge1}p^{-(2^j-1)}$ and a computable $p$-adic unit $y_p\in\Zp$ such that $|q|\,\|q\alpha_p\|\,|q-y_p|_p\ge 1/(64p^2)$ for every nonzero integer $q$ (with real shift zero; in particular $1/256$ for $p=2$). This disproves the inhomogeneous mixed Littlewood conjecture posed by Bugeaud, Drmota, and de Mathan (\emph{Acta Arith.} 128, 2007, p.~108, equation~(4)). We further establish a necessary and sufficient digit criterion for the two-sided obstruction on a continuum family of slopes, show that every rational $p$-adic shift satisfies the zero-liminf assertion even for positive denominators, and prove that for any countable collection of slopes in this family the intersection of their exceptional shift sets is absolute winning in $\Zp$, has Hausdorff dimension one in every nonempty ball, and has Haar measure zero.
\end{abstract}

\maketitle

\section{The question and the counterexample}
Write $\|t\|=\min_{a\in\Z}|t-a|$ and $|p|_p=p^{-1}$. In 2007 Bugeaud,
Drmota and de Mathan~\cite[p.~108, equation (4)]{BDM} asked whether
\[
       \liminf_{\substack{q\to+\infty\\ q\in\Z}}
       q\,\|q\alpha\|\,|q-y|_p=0
\]
for every real $\alpha$, every prime $p$ and every $y\in\Zp$.
The answer is negative.

\begin{theorem}\label{main}
For each prime $p$ set
\[
 n_j=2^j-1,\qquad Q_j=p^{n_j},\qquad
 \alpha_p=\sum_{j\ge1}Q_j^{-1},\qquad
 A_j=Q_j\sum_{h=1}^j Q_h^{-1}.
\]
The number $\alpha_p$ is badly approximable. The following rule defines
one $p$-adic unit $y_p$. Set $r_0=0$. For $k=1,2,\ldots$ write
$i=i(k)=\min\{j:n_j\ge k\}$ and take
\[
 c_k=\begin{cases}1& k\text{ odd},\\ A_i& k\text{ even},\end{cases}
 \qquad r_k=r_{k-1}+b_kp^{k-1},
\]
using the least $b_k\in\{0,\dots,p-1\}$ with
$\|c_kr_k/p^k\|\ge1/4$. Then $y_p=\lim_k r_k$ in $\Zp$ satisfies
\begin{equation}\label{bdm}
 \boxed{\displaystyle
 |q|\,\|q\alpha_p\|\,|q-y_p|_p\ \ge\ \frac{1}{64p^2}
 \qquad(q\in\Z\setminus\{0\}).}
\end{equation}
\end{theorem}

\noindent In particular for $p=2$ the bound is $1/256$.
The homogeneous conjecture remains separate. Indeed
$Q_j\|Q_j\alpha_p\|\,|Q_j|_p=\|Q_j\alpha_p\|\to0$.

\section{A monotone quantity at successive denominators}
We prove the estimate in a slightly more general form. Fix a positive
integer $S$, let $n_1=1$ and set
\[
 n_{j+1}=2n_j+s_j,\quad 1\le s_j\le S,\qquad
 Q_j=p^{n_j},\qquad \xi_j=\sum_{h=1}^j\frac{\sigma_h}{Q_h},
 \quad \sigma_h\in\{-1,1\}.
\]
Let $\alpha=\lim_j\xi_j$. The $s_j$ are integers and $A_j=Q_j\xi_j$ is a unit modulo $p$.
The theorem uses $s_j=\sigma_j=1$. For any fixed $q\in\Z\setminus\{0\}$
put
\[
 u_j=\|q/Q_j\|,\qquad x_j=\|q\xi_j\|,\qquad
 F_j=Q_ju_jx_j-\frac{u_j^2+x_j^2}{p}.
\]

\begin{lemma}\label{mon}
If $Q_j\nmid q$, then $F_{j+1}\ge F_j$. In particular,
\begin{equation}\label{Fbound}
 |q|\,\|q\alpha\|\ \ge\ \max\{1/(2p^S),F_j\}
 \qquad\text{whenever }Q_j\nmid q .
\end{equation}
\end{lemma}
\begin{proof}
Use $Q=Q_j$, $C=p^{s_j}$, $Q'=Q_{j+1}=CQ^2$ and $T=Q'/Q=CQ$.
Abbreviate $(u_j,x_j)=(u,x)$ and $(u_{j+1},x_{j+1})=(v,z)$.
Let $w=u/T$ and $t=v+z$. We claim
\begin{equation}\label{basic}
 v,z\ge w,\qquad  x\le t\le1,\qquad Qu\ge1 .
\end{equation}
Indeed $\|Tq/Q'\|=u$ and $\|Tq\xi_{j+1}\|=u$ since $T\xi_j$
is integral. Now $\|T\xi\|\le T\|\xi\|$. Also
$q\xi_{j+1}=q\xi_j+\sigma_{j+1}q/Q'$, so $x\le z+v$.
Finally $Qu$ is a nonzero integer by hypothesis.

The following identity is the reason for the correction in $F_j$.
Using $Q'w=Qu$ and $Q'w^2=u^2/C$, expand
\begin{align}
 F_{j+1}-F_j
 &=Q'(v-w)(z-w)
   +(t-x)\left(Qu-\frac{t+x}{p}\right)\notag\\
 &\hspace{14mm}
   +\left(\frac1p-\frac1C\right)u^2+\frac{2vz}{p} .
 \label{identity}
\end{align}
Every term is nonnegative by~\eqref{basic}, $C\ge p$ and $t+x\le3/2$.
The condition $Q_j\nmid q$ persists at all subsequent steps.
Since $Q_ju_j=|q|$ eventually, $F_j$ tends to
$|q|\,\|q\alpha\|-\|q\alpha\|^2/p$.

For the uniform bound let $j$ be the first index with $Q_j\nmid q$,
taking $Q_0=1$. Then $Q_{j-1}\mid q$, so $u_j=x_j\ge Q_{j-1}/Q_j$.
As $Q_j\ge p$ and $Q_j\le p^S Q_{j-1}^2$,
\[
 F_j=(Q_j-2/p)u_j^2\ge Q_{j-1}^2/(2Q_j)\ge1/(2p^S).
\]
This proves both claims, including bad approximability and irrationality.
\end{proof}

\section{The two residue tests}
For $y\in\Zp$ let $r_k$ denote its representative in $[0,p^k)$ modulo
$p^k$. Use $i=i(k)$ as in Theorem~\ref{main}, with the exponents of
the chosen slope. Define
\[
 U_k=\|r_k/p^k\|,\qquad V_k=\|A_i r_k/p^k\|,\qquad k\ge1 .
\]
These quantities are unchanged if $r_k$ is replaced by any integer in
the same residue class. At every $k\ge2$,
\begin{equation}\label{step}
 U_k\ge U_{k-1}/p,\qquad
 \begin{cases}
 V_k\ge V_{k-1}/p &\text{if }i(k)=i(k-1),\\
 V_k=U_k &\text{otherwise}.
 \end{cases}
\end{equation}
The inequalities follow by multiplying the arguments by $p$.
At an index change $k=n_{i-1}+1$. Then
$A_i=\sigma_i+p^{n_i-n_{i-1}}A_{i-1}\equiv \sigma_i\bmod p^k$
since $n_i-n_{i-1}\ge n_{i-1}+1$. This proves the equality.

\begin{lemma}\label{test}
Suppose $y$ is a unit and $U_k,V_k\ge a$ for every $k\ge1$, where
$0<a\le1/2$. Then for every nonzero integer $q$,
\[
 |q|\,\|q\alpha\|\,|q-y|_p\ge
                 \min\left\{\frac{1}{2p^S},\,\frac{a^2}{2(1+p^{S-1})}\right\}.
\]
\end{lemma}
\begin{proof}
The $U_k$ bound precludes $y\in\Z$, so $k=v_p(q-y)$ is finite.
For $k=0$ use~\eqref{Fbound}. For $k\ge1$, $q$ is a unit, so
$Q_i\nmid q$. The congruence $q\equiv r_k\bmod p^k$ gives
\[
 (Q_i/p^k)u_i\ge U_k,\qquad (Q_i/p^k)x_i\ge V_k .
\]
Also $u_i+x_i\ge a$. For $i=1$ this follows from $k=n_1=1$.
For $i\ge2$, since $n_{i-1}<k$, we have
$x_{i-1}=V_{n_{i-1}}\ge a$ and $x_{i-1}\le u_i+x_i$.
Use the former two inequalities on the smaller of $u_i,x_i$ and
the sum on the larger. It follows that
\[
 Q_i u_i x_i\ge p^k a^2/2,\qquad
 |q|\|q\alpha\|\ge F_i\ge p^k a^2/2-1/(2p).
\]
By~\eqref{Fbound}, $1/(2p)\le p^{S-1}|q|\|q\alpha\|$.
Rearrange and multiply by $p^{-k}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Each $c_k$ is a unit, so the $p$ candidate arguments modulo one
are a translate of the $p$-point grid. Some point is within $1/(2p)$
of $1/2$, proving existence. At $k=1$ both tests are at least $1/4$,
so $y_p$ is a unit. At each later depth the chosen test is at least
$1/4$ and the other is at least $1/(4p)$ by~\eqref{step} and alternation.
Since $a^2/(2(1+p^{S-1}))=1/(64p^2)<1/(2p)$ at $a=1/(4p)$ and $S=1$, Lemma~\ref{test} gives~\eqref{bdm}.
\end{proof}

\section{The exact criterion for two-sided failure}
For the full family in Section 2 write
\[
 \mathcal Y_p(\alpha)=\left\{ y\in\Zp:
 \liminf_{\substack{|q|\to\infty\\q\in\Z}}
        |q|\|q\alpha\|\,|q-y|_p>0\right\}.
\]
The next result concerns both signs together. Membership implies a
counterexample to the original positive-denominator assertion.

\begin{theorem}\label{criterion}
For every $y\in\Zp$ we have
\[
 y\in\mathcal Y_p(\alpha)
 \quad\Longleftrightarrow\quad
 \liminf_{k\to\infty}\min(U_k,V_k)>0 .
\]
Every rational $y\in\Zp$ gives liminf zero even with $q>0$.
\end{theorem}
\begin{proof}
If the tests are eventually bounded below by $a>0$, then $y\notin\Z$
since for an integer $y$ we have $U_k\le |y|p^{-k}$. For large $k$,
the preceding endpoint $n_{i(k)-1}$ is also in the range of the bound.
If $k=v_p(q-y)$ is this large, $U_k>0$ implies $Q_i\nmid q$.
The proof of Lemma~\ref{test} now applies verbatim. For bounded $k$
use $|q|\|q\alpha\|\ge1/(2p^S)$ from Lemma~\ref{mon}.

Conversely, first suppose $V_k\to0$ along a subsequence.
For $i=i(k)$ choose an integer $b\equiv A_i r_k\bmod p^k$ with
$|b|=p^kV_k$. As $A_i$ is invertible modulo $Q_i$, choose $q$ in
$[1,Q_i]$ with $A_iq\equiv b\bmod Q_i$. Then $q\equiv r_k\bmod p^k$.
Since $|\alpha-\xi_i|\le 2/Q_{i+1}$,
\[
 q\|q\alpha\|\,|q-y|_p
 \le \frac{q}{p^k}\left(\frac{|b|}{Q_i}+\frac{2q}{Q_{i+1}}\right)
 \le V_k+\frac{2}{p^{k+1}}\longrightarrow0 .
\]
These positive $q$ tend to infinity. Indeed $\|q\xi_i\|\le V_k\to0$,
so a bounded subsequence would contradict irrationality. At $y=0$ this gives $q=Q_i$.

If $U_k\to0$ along a subsequence and $y\notin\Z$, choose the integer
$q\equiv r_k\bmod p^k$ of least absolute value. Then $|q|\to\infty$,
since a bounded subsequence would give $y\in\Z$. The product is at most
$U_k/2$. For $y\in\Z$, $V_k=U_k\to0$ along the index changes,
already covered. This proves the equivalence.

Finally write $y=c/d$ with $d>0$ prime to $p$. In $\Z/d\Z$, the
partial sums of $\sum_h\sigma_h p^{-n_h}$ repeat a value infinitely
often, with inverse powers taken modulo $d$. Thus for arbitrarily large
$j<i$ the integer $B=\sum_{h=j+1}^i\sigma_h p^{n_i-n_h}$ is divisible
by $d$. Set $k=n_i-n_j>n_{i-1}$. Then $i=i(k)$, $A_i\equiv B\bmod p^k$
and $Br_k\equiv Bc/d\bmod p^k$ as ordinary integers. Hence
\[
 V_k\le |c/d|\sum_{h=j+1}^i p^{n_j-n_h}
        \le 2|c/d|p^{n_j-n_{j+1}}\longrightarrow0 .
\]
The positive-denominator construction above applies.
\end{proof}

\section{Size and stability of the set of shifts}
\begin{theorem}\label{win}
For any nonempty countable collection of the slopes in Section 2 at
a given prime, the intersection of their sets $\mathcal Y_p(\alpha)$
is absolute winning in $\Zp$, has Hausdorff dimension one in every
nonempty ball and has Haar measure zero.
\end{theorem}
\begin{proof}
List the tests $U$ and the test $V$ of every listed slope, numbering
them $h=1,2,\ldots$ and repeating if necessary. On round $m\ge1$
attend to test $h=1+v_2(m)$. Each test recurs with a bounded gap
depending on its index. By~\eqref{step}, if each test is kept above
a fixed positive threshold at its own sequence of depths with bounded
gaps, then every test has a positive eventual lower bound. Indeed
first do this for $U$, then for each $V$ separately, since a reset
takes the value of $U$. Apply Theorem~\ref{criterion}.

For the dimension assertion, start in any prefix ball and mark every
$L$th new digit for a fixed $L\ge2$. At each marked digit make the
scheduled test at that depth at least $1/4$, by the grid argument.
Use the least such digit and choose all unmarked digits independently
and uniformly. For any $m$ additional specified digits the mass of
their cylinder is at most $p^{-m+\lfloor m/L\rfloor}$. The mass
distribution principle gives dimension at least $1-1/L$. Let $L$
grow. The ambient space has dimension at most one by its $p^m$ balls
of radius $p^{-m}$. For Haar measure the digits are independent uniform,
so runs of zeros of every fixed length occur infinitely often almost
surely by testing disjoint blocks. Thus $\liminf U_k=0$ almost surely.

We give the absolute game argument explicitly, using the metric game
of~\cite{FLS} with initial radius at most one. Fix $0<\beta<1/(5p)$.
For a closed ball of radius $R$ played by Bob, Alice deletes one closed
ball of radius at most $\beta R$. Bob plays inside his previous ball,
disjointly from the deletion, at radius at least $\beta R$. The new
radius plus the distance moved by the centre must be at most $R$.
Write $d=\lceil-\log_p R\rceil$, so Bob's ball specifies $d$ digits,
and $g=\lceil-\log_p\beta\rceil$. The $p^g$ descendants at depth
$k=d+g$ have radius $p^{-k}\le\beta R$. The scheduled test at $k$
uses a unit coefficient, giving a translated $p^g$-point grid.
At most one descendant gives a distance strictly below $1/(2p^g)$.
Delete this descendant, or any one if there is none.

A reply is always possible. Consider the old centre and a point
at distance $D$ from it, where $D$ is the largest power of $p$
at most $(1-\beta)R$. Then $D>(1-\beta)R/p>\beta R$.
At least one of the two balls of radius $\beta R$ avoids the
deletion by the ultrametric inequality, and both satisfy the
centre condition. Every legal reply advances depth by at least
one and at most $g$. Consequently the nested balls determine a point and the depths
$k=d+g$ used for each individual test have bounded gaps. The point
passes every scheduled test at threshold $1/(2p^g)$ and hence lies
in the intersection. This proves absolute winning.
\end{proof}

There are continuum many distinct slopes already with all signs
positive and $s_j\in\{1,2\}$, by uniqueness of their nonterminating
base-$p$ expansions. Theorem~\ref{win} concerns any countable list
from this family. It does not assert one shift for the whole family.

\section{Example, context and scope}
\paragraph{Initial digits.}
The first 24 digits of the shift of Theorem~\ref{main} can be obtained
using integer arithmetic. At depth $k$, for $r=r_{k-1}+bp^{k-1}$,
compute $v$ as the least nonnegative residue of $c_kr$ modulo $p^k$.
Use the first $b$ with $4\min(v,p^k-v)\ge p^k$. The digit column
below is read from left to right starting at the units place.
\[
\begin{array}{r|l|r}
p& b_1 b_2\cdots b_{24}&y_p\bmod p^{24}\\ \hline
 2&\mathtt{101010101010110100101010}&5551445\\
 3&\mathtt{111110111010101110101010}&35318043184\\
 5&\mathtt{211110211020202110202110}&3059583027844532\\
 7&\mathtt{222220222020202220202220}&9099652530814836286
\end{array}
\]
For example, $p=2$ gives
$\alpha_2=2^{-1}+2^{-3}+2^{-7}+2^{-15}+\cdots$.
The residues of $y_2$ begin $1,1,5,5,21,21,85,85$ at depths one
through eight. The infinite digit rule is essential. Substituting
any finite truncation permanently gives a rational shift, which
satisfies the original zero-liminf assertion by Theorem~\ref{criterion}.

\paragraph{Prior work.}
Bugeaud, Drmota and de Mathan~\cite{BDM} proved the zero-liminf
statement under conditions on the continued fraction, including
arbitrarily long repetitions of a fixed block. Aka, Gorodnik, Vishe
and Yifrach~\cite{AGVY} obtained simultaneous approximation for
all real and $p$-adic shifts at almost every slope and every quadratic
irrational, using signed denominators. Our result concerns exceptional
slopes with the real shift fixed at zero. The slope itself is a familiar
example. It equals $pf(p)-1$ for $f(p)=\sum_{j\ge0}p^{-2^j}$.
See Shallit~\cite[Theorem 4]{Shallit} on bounded partial quotients,
and van der Poorten and Shallit~\cite{fold} on folding.

The two-distance approach was motivated by Moshchevitin's argument
for two shifted real factors~\cite{Mos}. In the present problem
the truncation denominators grow quadratically. A constant fractional
loss at each step would not suffice. The correction in~\eqref{identity}
lets us retain a lower bound indefinitely, and the two residue tests
supply its initial value at the depth selected by $q-y$.
No result about real or $p$-adic Littlewood conjectures is assumed
in the proof of Theorem~\ref{main}.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}